\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,urlcolor=blue,pdftitle={The Sharp Four-State Coin Problem},pdfauthor={Lin Tao}}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\title{The Sharp Four-State Coin Problem:\\A Hyperbolic-Tangent Crossover from Actual Absorption Flows}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\\href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\\\href{https://orcid.org/0009-0004-1291-515X}{ORCID 0009-0004-1291-515X}}
\date{26 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We determine the sharp asymptotic discrimination advantage of arbitrary
clocked four-state classical controllers observing independent signs
with biases \(\pm d\). With \(K=\log_2 n\) and \(c_*=\ln2/4\), the
optimal terminal-bit total variation is \(\tanh(c_*dK^2)+o_T(dK^2)\),
uniformly on \(0<dK^2\le T\) for every fixed finite \(T\). The maximal
fair derivative is \((\ln2/8+o(1))K^2\). A fixed fair partition,
relative score bounds for three live threshold labels, and a
deterministic recent window yield a sharp excess-score estimate weighted
by actual first absorption. A two-world comparison clips the exact
hazard rates and handles joint survival without assuming any balance of
survival between biases. Alternating legal paid tests attain the bound.
The ordering reduction and requisite three-state rare-event theorem are
proved internally.
\end{abstract}
\section{Introduction and main results}\label{introduction-and-main-results}

How efficiently can a clocked controller with only four states detect a minute bias in independent coin tosses? The clock may be arbitrarily long and vary the transition rule at each time, but the controller may not store its observation history. Fixed-width read-once branching programs have a known logarithmic detection scale: the recursive construction of Brody and Verbin {[}1{]} and lower-bound work of Steinberger {[}2{]} establish the fixed-width exponent; the latter bound is restated in Cohen, Ganor and Raz {[}3{]}, who extend the analysis to bounded conditional biases. Braverman, Garg and Zamir {[}4{]} study a different regime in which width varies with the horizon. Here the question is the sharp coefficient and the entire critical crossover for one fixed memory width. We extend the earlier width-three and protected-reset four-state analysis {[}5{]} to \textbf{all four-state controllers} without assuming resets, a protected label, or balanced survival.

\textbf{Model.} Observe \(n\) independent signs, \(q_\pm(t)=(1\pm t)/2\). At each of exactly \(n\) paid slots a controller with at most four physical labels uses an arbitrary state-and-sign-dependent update, with an input-independent clock; a prescribed initial state and one terminal bit are allowed. Independent private randomization can be presampled. No extra memory, adaptive clock, free stopping or rereading is allowed. Let \(p(t)\) be the terminal acceptance probability and \[
 A_{4,n}(d)=\sup |p(d)-p(-d)|,\qquad K=\log_2 n,\quad c_*=\frac{\ln 2}{4}.
\] This is terminal-bit total variation; equal-prior success is \((1+A_{4,n})/2\). All unmarked logarithms are natural.

\textbf{Theorem 1 (sharp critical curve).} For each fixed finite \(T>0\), uniformly over \(0<dK^2\le T\), \[
 \boxed{A_{4,n}(d)=\tanh(c_*dK^2)+o_T(dK^2).}
\] The little-oh is uniform even when \(dK^2\to0\).

\textbf{Theorem 2 (local coefficient and actual first-hit information).} In the same model, \[
 \sup |p'(0)|=(\ln2/8+o(1))K^2.
\] For any ordered threshold word with four physical states, the Fisher information of the genuine first-anchor-hit time and anchor (or surviving terminal label) satisfies \(J_{\rm real}(t)\le(c_*+o_T(1))^2K^4\) uniformly for \(|t|\le T/K^2\). The fair information bound is attained asymptotically by the same construction as Theorem 1. The observation is an analytical enlargement, not a physical record supplied to the controller.

Appendix A proves the exact ordering for both optimizing objectives and the inverse upper-tail compilation: an ordered word has three live labels \(1,2,3\) and absorbing analytical anchors \(0,4\); each paid slot is a pair of nondecreasing triples \(a\le b\) with entries in \(\{0,1,2,3,4\}\). Five threshold labels are not five retained physical states. The fixed live start and terminal upper tail determine a Boolean function of the real observation. Appendix B proves the uniform three-state rare-event bound needed for clamping: \[
 |p'(t)|\le [\log_2(\ell+1)+o_T(K)]p\ln(1/p)+O_T(K)p+e_n,
 \qquad e_n=4ne^{-40K},
\] for every paid three-state test of length \(\ell\le n\) and \(|t|\le T/K^2\), also for its complement.

The proof uses \(\delta=K^{-3/5}\), \(\gamma=\eta=K^{-1/5}\). Its decisive statement is an excess bound rather than a Fisher bound alone: on a common fixed fair partition, with \(S_j(t)\) entrance survival and \(h_{j,a}(t)\) conditional probability of first actual absorption in block \(j\) at anchor \(a\in\{0,4\}\), \[
 \sum_{j,a}S_jh_{j,a} (|\partial_t\ln h_{j,a}|-C_K)_+^2=o_T(K^4),
 \qquad C_K=(c_*+o_T(1))K^2.\tag{A}
\] True-death weighted charging bounds troublesome local scores; a deterministic recent-window budget bounds the remaining material. We then compare the original hazards in both worlds, not an integrated projected tangent.

Why not simply integrate a universal local log-odds bound? Repeating the single-target challenge in Section 6 with hazard \(r\) and \((\ln r)'(0)\sim c_*K^2\), exactly \(M\sim3/r(0)\) times, gives \(p=1-(1-r)^M\). Then \(p(0)\to1-e^{-3}\) and \(p'(0)/(p(0)(1-p(0))K^2)\to3c_* /(1-e^{-3})>2c_*\). Thus such a pointwise log-odds bound is false. The ROC comparison below is a genuinely two-world argument.

\section{Fixed fair partition and local records}\label{fixed-fair-partition-and-local-records}

Write \(I=[-d,d]\). All estimates are uniform for \(|t|\le T/K^2\), and words may depend on n and d.

\subsection{Fixed fair cuts and forcing certificates}\label{fixed-fair-cuts-and-forcing-certificates}

For a three-by-three substochastic fair live matrix \(U\), define \(u_i=\sum_k U_{ik}\) and \[
 W(U)=\max_{i<j}\sum_{k<l}|U_{ik}U_{jl}-U_{il}U_{jk}|.
\] The exterior-square identity and row-sum norm give \(W(U)\le1\) and \(W(UV)\le W(U)W(V)\). If \(a\) maximizes \(u_i\) with \(u_a>0\), set \(\pi=U_a/u_a\). Summing signed minors gives \(\|U_i-u_i\pi\|_1\le 2W(U)/u_a\le2\sqrt{W(U)}\), because \(W(U)\le u_a^2\). The zero matrix is immediate. Call a subword a cut if some probability vector \(\pi\) satisfies \(\|U_i-u_i\pi\|_1\le\delta\) for all rows. No cut implies \(W(U)>\delta^2/4\).

Greedily partition the paid word at the first such cut at fairness, followed by a possibly unfinished block. No proper prefix of a minimal block is a cut. Any subinterval ending before its last slot also has no cut: multiplication by the earlier substochastic prefix preserves the additive bound. For auxiliary \(0<c\le1/1000\), put \(\varepsilon=c^2/16\). If \(W(U)\ge1-\varepsilon\), choose an attaining input pair. Each start has killing probability at most \(\varepsilon\); their row overlap is at most \(\sqrt{3\varepsilon}\), for the absolute wedge sum is at most the product of row masses minus the diagonal products. Under the same signs, coalescence or an anchor hit is permanent, so exit from distinct live labels has probability at most \(2\varepsilon+\sqrt{3\varepsilon}<c\). Greedily split internals when the fresh-subword wedge first falls below \(1-\varepsilon\); the preceding interval preserves a chosen pair as just described, and the triggering slot is single and paid. By submultiplicativity and the proper-prefix lower bound, the resulting number of pieces is bounded by \[
 m\le C(1+\ln K)/c^2.
\] Both partitions are fixed at fairness.

A nonidentity ordered map on the three live labels has at most two distinct live images; if it preserves a distinct pair, its output pair is unique. Call a slot active if at least one sign acts as a nonidentity on live labels. Let \(R\) be the longest realized identity streak in active slots, not counting slots with both maps identity. The latter remain paid.

At any bias, for an event E and a forcing coordinate certificate \(C_E(X)\) on words inside E, cancellation of internal edges gives \[
 |P_t'(E)|\le E_t[1_E|C_E(X)|]/(1-|t|).
\] For each coordinate, condition on all others, giving derivative one-half the difference of the two indicator values. Express a nonzero term using its endpoint inside E, weighted by \(1/(2q_\pm)\). All flips not in the forcing certificate preserve membership. Inactive identities contribute no boundary edges. The needed certificates are wordwise. For pair exit by the end, fix the first exit sign, the last preceding realized nonidentity sign if any, and intervening active identity signs. Any alternate earlier history either exits sooner or maps the surviving pair to the same unique live pair at that nonidentity. Thus exit by the end is forced, using at most \(R+2\) signs; exact exit time need not be forced. Define a virtual terminal pair by the last nonidentity's unique live pair, a fixed dummy if it has none, or the prescribed input pair if none occurred. Fix that sign and all subsequent active identities, at most \(R+1\) signs. The actual surviving terminal-pair event equals its virtual label event minus the intersection with exit; the latter uses the union of the certificates, at most \(2R+3\). Under bias, \[
P_t(R\ge r)\le n[(1+|t|)/2]^r,\quad E_tR=O_T(K).
\] Therefore both arbitrary pair exit-by-end probabilities and surviving terminal pair atom probabilities have unconditional derivatives \(O_T(K)\), for every input pair and interval. The fair chosen input pair has exit probability at t at most \(c+O_T(K^{-1})\le2c\) for the three auxiliary choices used below (fixed small c, \((1+\ln K)^{-1/4}\), and \(K^{-1/8}\)). Every suffix has an input pair with exit probability at most \(2c/(1-2c)\) by averaging over the original pair on prefix survival. Suffix pair choices may be selected at the differentiation point, but are fixed while taking that derivative, as throughout the fixed-word calculation.

\subsection{Biased record estimates, including true hit time}\label{biased-record-estimates-including-true-hit-time}

We now prove the uniform local information and entropy estimates.

\begin{itemize}
\tightlist
\item
  If the selected pair has exit probability C\ensuremath{\leq}1/10, its prefix surviving mass that also survives a specified nonidentity sign is at least \(1-C-C/q_{\min}\), where \(q_{\min}=(1-|t|)/2\). Indeed prior exit is at most C and the mass killed by that sign before its probability factor is at most \(C/q_{\min}\). The lower bound exceeds a fixed positive constant. Its derivative is \(O_T(K)\) by the unconditional prefix-pair atom bounds just established. A nonidentity ordered map on three live labels has at most two live output labels, so every surviving pair maps to a uniquely determined pair.
\item
  Decompose terminal surviving pair atoms by the last realized nonidentity sign: prefix mass as above, sign probability, subsequent identity factors with specified unique output pair. For at most 100K active trailing identities the relative score is \(O_T(K)\), since sign scores have magnitude \ensuremath{\leq}2. Longer trailing identity events have total probability \(\le((1+|t|)/2)^{100K}=\exp[-100K\ln2+O_T(1/K)]\); their absolute derivative is at most 2n times this mass. The no-reset case obeys the same estimate. Thus surviving terminal pair atoms have \(|p'|\le C_T Kp+C_T e^{-60K}\). First-pair-exit atoms satisfy it as well by summing finitely many prefix pair atoms multiplied by the sign probability of the specified exit image.
\item
  Reveal the following actual-row record: first realized nonidentity sign/time, then selected pair exit time/image or final surviving pair. If the selected pair exits at the first reset, the actual row is determined by that sign; this event has unconditional probability at most the chosen pair exit probability and is included in the restart bound. Its first-reset score has uniformly bounded Fisher by geometric active trials. After a surviving first nonidentity, the actual live row is a pair endpoint or is already an anchor. Its lower/upper endpoint identity, determined by that first sign and the known initial row, remains fixed while the ordered pair stays distinct; hence an actual hit is identifiable from the pair image at exit. For any possible sign whose output pair survives, the originally selected pair sends mass at least \(q_{\min}(1-C-C/q_{\min})\) to that unique output pair. Its remaining exit probability is therefore \(O(c)\), independent of the mass of a rare first-reset record. If the actual row is still live at pair exit, recurse on a fresh suffix. Each reveal restarts with probability \(c_s=O(c)<1/2\) at most, conditional on its start, by the selected suffix-pair bound. The pair-atom relative estimate gives Fisher \(O_T(K^2)\) per conditional reveal, splitting at \(e^{-45K}\), bounding tinier atoms by the raw score 2n. This record determines the actual endpoint AND the first real anchor hit slot if present. An actual hit occurs either on first reset, at pair exit (when following a pair endpoint), or in a later recursion. Stop revealing when the actual hit occurs. Orthogonality of conditional score increments gives \(O_T(K^2)\) per high-preservation interval; each single triggering slot costs \(O_T(1)\). For fixed c the full augmented-row information is \[
   I^{\rm aug}_{ji}(t)\le B_K^2=C_T K^2(1+\ln K). \tag{2.1}
  \] This includes all starting rows, fixed fair minimal blocks, unfinished prefixes, and the record stopped on actual hit.
\item
  For entropy estimates, retain the same real stopped-record construction. Clip conditional reveal scores at first-reset streak \textgreater100K or atom mass \textless{}\(e^{-45K}\). Per reveal the exceptional probability is \(O_T(ne^{-45K})\); raw score \ensuremath{\leq}2n, at most O(n) reveals, total L1 error \(O_T(n^3e^{-45K})=o(e_n)\). On retained reveals the score is \(O_T(K)\); depth N has geometric tail \(c_s^r\). With fixed c, after centering the clipped score divided by K, the conditional log moment generating function is \ensuremath{\leq}\(C_T s^2\) for small fixed \textbar s\textbar, by the exponential absolute moment and Taylor's integral formula. Multiply over \(m=O(1+\ln K)\) intervals and optimize using conditional Jensen on an event of probability p.~With variable c the magnitude bound is \(C_T K(m+N_{\rm tot})\), and \(E e^{a N_{\rm tot}}\le(1-\sqrt{c_s})^{-m}\) at \(a=\frac12\ln(1/c_s)\). The entropy inequality therefore yields, with \(u=\ln(1/p)\), \[
  \begin{split}
   |p'|&\le C_T Kp[\sqrt{(1+\ln K)u}+u]+e_n,\\
   |p'|&\le C_T Kp\left[m+
      \frac{u+O(m\sqrt c)}{\ln(1/c)}\right]+e_n,\quad
   m\le C(1+\ln K)/c^2.
  \end{split} \tag{2.2}
  \] These apply to actual augmented atoms, endpoint events, and stopped-record events. The constants absorb c\_s=O(c). Taking \(c=(1+\ln K)^{-1/4}\) in the second estimate gives \(o_T(K)pu+e_n\) uniformly when \(u>(1+\ln K)^2\), since \(m/u=o(1)\) and \(\ln(1/c)\to\infty\). Taking \(c=K^{-1/8}\) gives \(o_T(K^2)p+e_n\) uniformly on \(u\le10K\). All the record derivative selections are made at the evaluation bias and held fixed for that calculation.
\end{itemize}

\subsection{Uniform contraction at the fair cuts}\label{uniform-contraction-at-the-fair-cuts}

The augmented row law has \(\|P'_{ji}(t)\|_1\le B_K\) by (2.1) and Cauchy--Schwarz, so the same holds for the live subrow and its survival. If the fair cut used reference pi\_0, then for all t \[
 \|U_i(t)-u_i(t)\pi_0\|_1\le\delta+2dB_K\le 2\delta. \tag{2.3}
\] Here \(dB_K=O_T(\sqrt{1+\ln K}/K)=o(\delta)\). This is absolute approximate rank-one contraction; it says nothing about equality of the total survival in the two worlds.

\section{Uniform transport and projection}\label{uniform-transport-and-projection}

At each bias use the actual biased base law, and denote entrance live masses, survival and conditional law by w\_j(i), S\_j, rho\_j(i)=w\_j(i)/S\_j. Null events are identically zero throughout (-1,1), so omit their scores. The block row total absorption is c\_ji. Pointwise at t freeze the local derivative of rows \(c_{ji}\ge\gamma\), keeping the entire base law fixed. This defines a tangent, not an actual alternative program or an assumed integrable path of projected kernels. We always return to original derivative estimates before integrating over bias.

\textbf{Projection.} Revealing the block path including actual hit record, the difference of original and projected scores is a sum of conditional mean-zero row increments, with squared norm at most \(B_K^2\sum_{c_{ji}\ge\gamma}w_j(i)\le B_K^2/\gamma\), using \(\sum w_j c_{ji}\le1\). Conditional expectation onto the actual first-hit/terminal-live observation Y contracts the difference: \[
 \|\ell_Y^{\rm orig}-\ell_Y^{\rm proj}\|_{L^2(P_t)}
 \le B_K/\sqrt\gamma=o_T(K^2). \tag{3.1}
\] This controls the actual score difference, not merely the difference of two norms. All raw projected path scores are bounded by 2n, since the retained row sources are pieces of actual paid sign scores; centered conditional scores are bounded by 4n.

\textbf{Live information.} For centered score \(s_j(i)=(\ln\rho_j(i))'\), let \(F_j=\sum_iw_j(i)s_j(i)^2\). The following pair coupling, applied to (2.3), bounds inherited weighted centered information at a cut of conditional survival b by \(\min(1,2\delta/b)F_j\). Explicitly, couple normalized surviving rows simultaneously to the common reference, giving pair mismatch probability at most \(\min(1,\delta/u_i+\delta/u_k)\). Multiply by \(u_i u_k\) in the posterior-pair variance representation; the lost same-output variance has coefficient \(1/\alpha(G)\ge1\), where \(\alpha_i=\rho_i u_i/b\). In detail, conditional on survival the input law is \(\alpha_i=\rho_i u_i/b\). The common-reference randomness is independent of this input. Revealing it can only increase the information of the output; conditional on each realization, a class \(G\) of inputs with the same image loses variance \(\alpha(G)^{-1}\sum_{i<k\in G}\alpha_i\alpha_k(s_i-s_k)^2\). It follows that the inherited weighted variance is at most
\[
 Sb\sum_{i<k}\alpha_i\alpha_k(s_i-s_k)^2\Pr(Y_i\ne Y_k)
 \le (2\delta/b)F_j.
\]
Here \(u_i u_k\Pr(Y_i\ne Y_k)\le\delta(u_i+u_k)\le 2\delta\) and the pair representation of input variance is used. The independent nonamplification bound follows by dropping conditional means. No division by the survival of rare input rows is required. Adding the fresh norm bounded by (2.1): \[
 \sqrt{F_{j+1}}\le\min(1,\sqrt{2\delta/b})\sqrt{F_j}+B_K\sqrt{S_j}.
\] For \(b\ge\sqrt{2\delta}\), inherited norm contracts by \((2\delta)^{1/4}\); for \(b<\sqrt{2\delta}\) the source weight sqrt(S) at successive such cuts decays geometrically by the same factor. Sum those two geometric series; the last unfinished prefix costs at most one fresh term. Thus for either tangent and every physical prefix, \[
 F_{\rm live}\le C_T K^2(1+\ln K). \tag{3.2}
\]

\textbf{True absorption chain.} For a true exit atom y within block j, put \(\kappa_y=\sum_i w_i q_{i,y}\), \(h_j=\sum_y\kappa_y/S_j\). Conditional exit score \[
 g_y=E[s_j(i)\mid y]+\mathrm{fresh}_y,\quad
 \mathrm{fresh}_y=E[q'_{i,y}/q_{i,y}\mid y] \tag{3.3}
\] uses the posterior weights \(w_iq_{i,y}/\kappa_y\). The conditional block information is \[
 \sum_y\kappa_y g_y^2+
       (\sum_y\kappa_y g_y)^2/[S_j(1-h_j)] . \tag{3.4}
\] If h\_j=1 the second term is zero (conditional exit mass is identically1). Revealing input row and augmented outcome bounds (3.4) by \(F_j+S_j B_K^2=O_T(B_K^2)\) for both tangents. Before \(S_j<n^{-6}\) there are at most \(1+6\ln n/\eta\) blocks with \(h_j\ge\eta=\gamma\), so their total information is \(O_T(K^3(1+\ln K)/\eta)=o_T(K^4)\). For the late tail use the conditional observation of the remaining entire word, whose centered score has magnitude \ensuremath{\leq}4n, weighted by \ensuremath{\leq}\(n^{-6}\) survival; its chain-rule contributions sum to \ensuremath{\leq}\(16n^{-4}\). Terminal conditional live Fisher is \(o_T(K^4)\) by (3.2). For \(h_j<\eta\) the survival term of (3.4) is at most \(\eta/(1-\eta)\) times the exit energy, by Cauchy--Schwarz.

Fresh exit terms of (3.3) have total squared norm \(o_T(K^4)\): on augmented row atoms \(q_{i,y}\ge e^{-10K}\), use (2.2) with \(c=K^{-1/8}\) to get relative \(o_T(K^2)\); smaller atoms contribute \(O(n^3e^{-10K})\) by raw score 2n and the O(n) true exit-row atom count. Since \(\sum_y\kappa_y\le1\), conditional Jensen transfers this estimate to fresh\_y.

We prove the following stronger version of the fair window result, on the real exit-row subprobability measure \(\mu(j,i)=w_j(i)c_{ji}\): \[
 \sum_{j,i:h_j<\eta}\mu(j,i)(|s_j^{\rm proj}(i)|-C_K)_+^2=o_T(K^4),
 \quad C_K=(c_*+o_T(1))K^2. \tag{3.5}
\] Unlike a mere bound on the whole norm, (3.5) excludes significant mass-weighted excess beyond the sharp amplitude.

\section{Deterministic recent windows and the sharp excess estimate}\label{deterministic-recent-windows-and-the-sharp-excess-estimate}

Take \(r_*=\lceil100K/\ln K\rceil\), \(a_j=\max(1,j-r_*)\). Fix the actual conditional starting law of the window at the differentiation point, and let its centered output score be sigma\_j. When \(S_j\ge n^{-6}\), the number of previous complete cuts with conditional survival \textless sqrt(2delta) is at most \((20\ln2+o(1))K/\ln K\). Thus a full recent window contracts its incoming old norm by \(\exp(-12K+o(K))\) or better, by (3.2) with no fresh sources in the difference. Short initial windows have zero old score. The squared difference summed over at most n entrances is negligible. Late lift is negligible by raw score 4n and actual future exit mass \ensuremath{\leq}\(n^{-6}\). Let \(b_j=S_j/S_{a_j}\) be window survival; before the late tail, \(b_j<K^{-1}\) can occur at most \(6r_*\ln n/\ln K=O(K^2/\ln^2 K)\) times by counting cumulative log survival decrements. By (3.2) these windows' squared lift is \(O_T(K^4/\ln K)\). Discard these sets.

On retained entrances write q\_ji for the unconditional window endpoint probability at i, lambda\_j for its paid length. Since \(w_j(i)=S_{a_j}q_{ji}\), \[
 \sum_{j,i:q>0}\mu(j,i)(\lambda_j+1)/q_{ji}\le3(r_*+1)n. \tag{4.1}
\] Each paid slot belongs to at most \(r_*+1\) windows, each has at most three endpoints, and the factor \(S_{a_j}c_{ji}\) is at most one. Counting also the unit term per window proves (4.1). Discard \(q<e^{-10K}\) by raw score bound and at most 3n endpoints.

\textbf{Good/bad score split.} In a block of length ell, from an input row with live output probability z and true absorption probability c, clamping 0-\textgreater1 and 4-\textgreater3 gives an ordinary three-state test of probability z+B, 0\ensuremath{\leq}B\ensuremath{\leq}c.~Stop the reveal at actual hit; (2.2) for its prefix score on the joint success event and Theorem B.1 on the independent clamped suffix, averaged by entropy concavity, give \[
 |B'|\le C_T KB[1+\ln K+\ln(1/B)]+C_T e_n .
\] For the prefix contribution, apply the exponential moment estimate to the stopped record jointly with the independent suffix success; its unconditional prefix moment is unchanged. For the suffix contribution use concavity of \(x\ln(1/x)\) over the stopped-record law, including no-hit zero success branches. Each paid slot after first true hit is fresh; no count of hit times multiplies the suffix floor because the weights of the stopped record sum to one. Apply Theorem B.1 to z+B. Concavity of \(x\ln(1/x)\), monotonicity on {[}0,1/e{]}, gives, using \(H(z+B)\le H(z)+(z/a)\ln(1/z)\) and \(H(B)\le(z/a)(\ln(1/z)+\ln a)\) for \(H(x)=x\ln(1/x)\), for \(z>a c,\ a=1+\ln K\), \[
 |z'|\le[\log_2(\ell+1)+o_T(K)]z\ln(1/z)+O_T(K)z+C_Te_n.
\] If \(u=\ln(1/z)>(1+\ln K)^2\), the variable-c part of (2.2) gives the identical required bound even with o\_T(K) instead of the log-length coefficient. Label all remaining transitions \emph{bad}: \(z\le a c\) AND \(u\le(1+\ln K)^2\). Their projected score magnitude is at most \(B_K^{\rm bad}=C_T K(1+\ln K)^2\) by (2.2); frozen rows have score zero. Zero atoms are excluded. This splits the signed local projected score into good and bad terms, not necessarily individually normalized tangents.

\textbf{Real death count.} At actual biased blocks the bad live probability is \ensuremath{\leq}\(3a c_{ji}\). Stop at first bad or death, sum their disjoint first-event histories, then restart after each bad. With \(D=3a\), the total number N of bad live transitions before true death or horizon has tail \(P(N\ge r)\le(D/(1+D))^r\), \(EN^2\le D+2D^2\). This holds for arbitrary biased Markov laws, in particular at every evaluation point; zero-score bad transitions may be included. Let Z\_j be the signed bad score sum on the j-window segment of the actual path; magnitude \ensuremath{\leq}\(B_K^{\rm bad}N\). Since the future true absorption in j is independent of earlier path given the entering row, Jensen on the disjoint first-death events gives \[
 \sum_{j,i}\mu(j,i)E[Z_j\mid{\rm alive}_j,i]^2
 \le (B_K^{\rm bad})^2 EN^2 .
\] The separate survival centering term is at most \[
 \sum_{j:S_j\ge n^{-6}} S_jh_j E[Z_j\mid{\rm alive}_j]^2
 \le (6\ln n+1)(B_K^{\rm bad})^2 EN^2
\] because the preceding sum of whole-row actual hazards is at most \(6\ln n+1\). Thus the centered bad norm squared is \(O_T(K^3(1+\ln K)^6)=o_T(K^4)\). No conditional rare-success count bound or nonoverlap of windows is claimed.

\textbf{Good score.} Conditioned on the endpoint event of probability \(q\), the path likelihood is its starting-law weight times the product of its actual transition probabilities, divided by \(q\). The entropy of a path of at most \(r_*+1\) ternary live labels is at most \((r_*+1)\ln3\); dropping the nonnegative starting-law surprisal gives the bound used next. The conditional path entropy yields \(E\sum\ln(1/z)\le\ln(1/q)+(r_*+1)\ln3\). Each local log-length coefficient is bounded by log2(lambda\_j+1). Floor terms cancel their transition probability when multiplied into path mass, sum over prefix masses and compatible suffixes, and are at most \(O_T(r_* e_n/q)\) after conditioning. The conditional survival mean uses the same bound with \(q=b_j\ge K^{-1}\) and is \(o_T(K^2)\). Uniformly on retained rows, \[
 |\sigma_j^{\rm good}(i)|
 \le[\log_2(\lambda_j+1)+o_T(K)]\ln(1/q_{ji})+o_T(K^2). \tag{4.2}
\] Indeed \(Kr_*=o(K^2)\) and the floor is negligible by \(q\ge e^{-10K}\). The (4.1) Markov exception \(\log_2((\lambda_j+1)/q_{ji})>(1+K^{-1/3})K\) has measure \(\le3(r_*+1)2^{-K^{2/3}}\); on it (4.2) is \(O_T(K^2)\). Off it, AM-GM gives \[
 \log_2(\lambda_j+1)\ln(1/q_{ji})\le(c_*+o(1))K^2.
\] Absorb all uniform remainders into \(C_K=(c_*+o_T(1))K^2\), nonnegative o-term if necessary. Therefore the good excess beyond C\_K has L2(mu) norm \(o_T(K^2)\). The inequality \((|x+y|-C)_+\le(|x|-C)_++|y|\), the old/bad bounds, and discarded-set total energy prove (3.5).

\subsection{Transfer to original conditional hazard scores}\label{transfer-to-original-conditional-hazard-scores}

The function \((|x|-C_K)_+^2\) is convex. Conditional Jensen in (3.3) transfers (3.5) to the inherited exit score excess; the fresh norm is negligible. High/late blocks' total energy was negligible by (3.4). Hence the projected conditional exit scores satisfy \[
 \sum_{j,y}\kappa_y(|g_y^{\rm proj}|-C_K)_+^2=o_T(K^4). \tag{4.3}
\] Use (3.1) on the actual observation Y. The difference of original and projected observation scores is the sum of differences of successive conditional scores given survival, and final live-label scores if any. For each entering row i, the entire augmented row law (exit atoms and living endpoint atoms) has \(\sum_o q'_{ji,o}=0\), both for an unfrozen row (normalization) and for a frozen row (all row derivatives zero). Hence the unconditional block outcome masses \(\kappa_{j,o}=\sum_i w_j(i)q_{ji,o}\) satisfy \(\sum_o\kappa'_{j,o}=S'_j\), for each tangent separately. On \(S_j>0\), the conditional outcome probabilities \(\kappa_{j,o}/S_j\) consequently have derivative sum zero. Their conditional log scores have zero conditional mean, even for the projected tangent; zero-probability atoms are omitted. The differences of those increments are therefore conditional mean-zero under the same base law and orthogonal. In particular that squared norm dominates \(\sum_{j,y}\kappa_y(g_y^{\rm orig}-g_y^{\rm proj})^2\); the survival-atom terms and final live terminal terms are other nonnegative summands of the chain rule. This proves (4.3) for original g by the excess triangle inequality. Conditional Jensen merging within-block exit atoms by anchor gives (A) with actual conditional hazard logs. This does not integrate the pointwise projected tangent.

We also obtain the uniform stronger Fisher upper \[
 \sqrt{J_{\rm real}(t)}\le(c_*+o_T(1))K^2, \tag{4.4}
\] by (4.3), total real exit mass \ensuremath{\leq}1, the low-hazard survival atom bound in (3.4), and negligible high/late/terminal information. We will use (4.4) only to control the \textbf{difference of a discarded survival tail}.

\section{Paired hazard comparison and the joint survival cutoff}\label{paired-hazard-comparison-and-the-joint-survival-cutoff}

\subsection{A common entrance-positive prefix}\label{a-common-entrance-positive-prefix}

Let \(e_{j,a}(t)=(|h_{j,a}'|-C_Kh_{j,a})_+\). An identically unreachable hazard has e=0. From (A) and Cauchy--Schwarz with the subprobability exit measure, \[
 \sum_{j,a} S_j(t)e_{j,a}(t)=o_T(K^2). \tag{5.1}
\] Fix ANY constant \(\xi\in(0,1/4)\). Select the first block J for which \(\min_{t\in I}S_{J+1}(t)<\xi\), if one exists; else retain the whole word. This is one index fixed for both worlds and for differentiation across I. At all retained entrances \(S_j(t)\ge\xi\) on I. Thus \[
 \sum_{j\le J,a} e_{j,a}(t)=o_{T,\xi}(K^2). \tag{5.2}
\] Take a \emph{fixed} high set \(\mathcal H=\{j\le J:h_j(0)\ge\eta/2\}\), low complement \(\mathcal L\). Its size is at most \(1+2\ln(1/\xi)/\eta\) by the fair survival product at the retained entrances (last block can cross). By the per-block conditional categorical information bound (3.4), for original conditional hazards, \[
 |h_{j,a}'(t)|,\ |h_j'(t)|\le C_T K\sqrt{1+\ln K}/\sqrt{\xi}. \tag{5.3}
\] This is just event-score Cauchy--Schwarz divided by entrance mass, not by 1-h. Hazard drift across I is \(O_{T,\xi}(\sqrt{1+\ln K}/K)=o(\eta)\), so all low blocks satisfy \(h_j(t)<\eta\) everywhere on I for sufficiently large n (depending on T,xi, not on d). For all high blocks replace their entire actual conditional categorical kernels by their fair kernels in each world, at absolute total anchor-probability discrepancy \[
 E_{\mathcal H}(t)\le C_{T,\xi}dK\sqrt{1+\ln K}(1+\eta^{-1})
    =o_{T,\xi}(dK^2). \tag{5.4}
\] This also bounds cumulative survival-factor discrepancy. No virtual infinite log rate at a high block with hazard one is used.

\subsection{Exact low-hazard rates and paired clipping}\label{exact-low-hazard-rates-and-paired-clipping}

For \(j\in\mathcal L\), set \(f(h)=-\ln(1-h)/h,f(0)=1\), \(\lambda_{j,a}(t)=f(h_j(t))h_{j,a}(t)\). The actual scalar conditional update \(v\mapsto h_{j,4}+(1-h_j)v\) is EXACTLY the time-one flow \(\dot v=\lambda_{j,4}(1-v)-\lambda_{j,0}v\) with these nonnegative constant rates. Its survival is \(\exp(-\lambda_{j,0}-\lambda_{j,4})\). This is not an Euler approximation. On h\ensuremath{\leq}eta, f and f' are bounded, f=1+O(eta); using \(|h'_j|\le C_K h_j+\sum_a e_{j,a}\), \[
 |\lambda_{j,a}'|\le C_K(1+C\eta)\lambda_{j,a}
     +f e_{j,a}+|f'|h_{j,a}\sum_b e_{j,b}.
\] Set \(L_K=C_K(1+C\eta)=(c_*+o_T(1))K^2\). By (5.2), \[
 \sum_{j\in\mathcal L,a} (|\lambda_{j,a}'|-L_K\lambda_{j,a})_+
       =o_{T,\xi}(K^2). \tag{5.5}
\] For any two parameter values \(t_1,t_2\in I\), with \(R_{12}=\exp(L_K|t_2-t_1|)\), integrate the two scalar differential inequalities for each nonnegative rate. Both directions, e.g. \[
 \lambda(t_2)\le R_{12}\lambda(t_1)
     +R_{12}\int_{\min(t_1,t_2)}^{\max(t_1,t_2)}
                    (|\lambda'|-L_K\lambda)_+\,dt ,
\] hold, regardless of the rate being zero at an endpoint. Therefore decrease whichever endpoint rate exceeds \(R_{12}\) times the other, leaving the smaller untouched. The two corrected rates have reciprocal ratio bounded by R\_12 (or both zero). Total absolute change over all low blocks and two anchors/worlds is \(o_{T,\xi}(|t_2-t_1|K^2)\). In particular at +/-d the common ratio is \(R=\exp(2dL_K)\), cost \(o_{T,\xi}(dK^2)\). There is no floor or unweighted per-block rate error.

\subsection{Joint-survival comparison}\label{joint-survival-comparison}

The prefix J only guarantees a crossing in some world, not at both. We now prove small survival throughout I after that crossing. If one exists pick \(t_0\) with \(S_{J+1}(t_0)<\xi\). Replacing high kernels changes a product of survival factors by at most the sum of their absolute changes, so uniformly, \[
 |S_{J+1}(t)-H e^{-\Lambda(t)}|\le E_\mathcal H(t),\quad
 H=\prod_{j\in\mathcal H}(1-h_j(0)),\quad
 \Lambda(t)=\sum_{j\in\mathcal L,a}\lambda_{j,a}(t).
\] From the sum of the low-rate differential comparisons, \(\Lambda(t)\ge R_{0t}^{-1}\Lambda(t_0)-o_{T,\xi}(dK^2)\) with \(R_{0t}\le R_T=\exp(2(c_*+1)T)\). If H=0, all replaced survivals are zero. Otherwise \(H\le1\) implies \[
 H e^{-\Lambda(t)}\le [H e^{-\Lambda(t_0)}]^{1/R_{0t}}
                      \exp(o_{T,\xi}(dK^2)).
\] For sufficiently large n uniformly on the critical interval, \(H e^{-\Lambda(t_0)}\le \xi+E_{\mathcal H}(t_0)\le(3/2)\xi<1\) by (5.4). Because \(1\le R_{0t}\le R_T\), raising a number in {[}0,1{]} to exponent \(1/R_{0t}\ge1/R_T\) can only decrease it relative to exponent \(1/R_T\). Thus \((\xi+E_{\mathcal H}(t_0))^{1/R_{0t}}\le(\xi+E_{\mathcal H}(t_0))^{1/R_T}\). The bound \(E_{\mathcal H}(t)=o_{T,\xi}(dK^2)=o_{T,\xi}(1)\), together with fixed \(\xi,T\), absorbs the exponential error and the product discrepancy into the factor 2. In particular for large n (depending on xi,T, uniformly on the critical bias interval), \[
 \sup_{t\in I}S_{J+1}(t)\le 2\xi^{1/R_T}. \tag{5.6}
\] This handles a large or exact extinction crossing block since all entrances had uniformly positive survival and high blocks were compared as ordinary probabilities. No uniform small full-world survival discrepancy is assumed.

If a crossing exists, truncate after J and assign all survivors terminal reject. The omitted acceptance event is a fixed event of the genuine first-hit/terminal-live observation Y (survived J and eventually accepted). Its probability q(t)\ensuremath{\leq}S\_\{J+1\}(t). By (4.4) and elementary event-score Cauchy--Schwarz, \(|q'(t)|\le C_T K^2\sqrt{2\xi^{1/R_T}}\). Therefore \[
 |q(d)-q(-d)|\le C_T (dK^2)\xi^{1/(2R_T)}. \tag{5.7}
\] The small tail is charged in \textbf{difference}, not in absolute mass; an O(xi) additive error would fail in the local regime.

If no crossing exists, retain all blocks including final tail. Its conditional terminal acceptance v(t) has \(|v'|\le C_{T,\xi}K\sqrt{1+\ln K}\) by (3.2) and \(S_{\rm end}\ge\xi\). Replace v(t) by v(0) in both worlds at cost \(o_{T,\xi}(dK^2)\). With a crossing, the common terminal payoff is zero. In both cases we have one common terminal value, a fixed prefix and (5.4)--(5.5) modifications with the stated small differential error.

\section{Two-world ROC and matching construction}\label{two-world-roc-and-matching-construction}

\subsection{Exact scalar conditioning}\label{exact-scalar-conditioning}

For each fixed bias let v\_j(t) be actual conditional eventual acceptance given true survival to block j. Then the elementary law of total probability on nested survival events gives \[
 v_j(t)=h_{j,4}(t)+(1-h_j(t))v_{j+1}(t). \tag{6.1}
\] The conditional acceptance uses the actual conditional distribution, not a row chosen by the analyst. This is valid despite arbitrary nonreset feedback inside the retained live labels. This representation is applied independently to the two ACTUAL hazard arrays, not to arbitrary vectors of terminal ROC values. It does not assert that the physical controller has scalar decision memory. We only compare already determined scalar affine products analytically.

Each time-one scalar nonnegative-rate flow is 1-Lipschitz on {[}0,1{]} in its input. At a fixed input the change is bounded by the sum of its two absolute rate changes: subtract the two affine ODEs, integrate the forcing with the contracting integrating factor, and use that both trajectories lie in {[}0,1{]}. The high common affine update discrepancy is at most the sum of anchor probability discrepancies. Hence in reverse block order (6.1), replacing high kernels and clipping low rates changes the response by at most sums (5.4),(5.5), not exponentially in the number of blocks. The analytically changed arrays need not correspond to any physical word.

\subsection{Two-world ROC invariant and uniform limit}\label{two-world-roc-invariant-and-uniform-limit}

We prove a scalar flow invariant. For \(R\ge1\) put \(a=1/(R+1),b=R/(R+1)\), and \[
 F_R(x)=\begin{cases}
 b(x/a)^{1/R}, & x\le a,\\
 1-a((1-x)/b)^R, & x\ge a .
 \end{cases}
\] It is increasing, concave, C1 at a, above the diagonal, with max vertical gap \(b-a=(R-1)/(R+1)\) (derivative one at a). The differential conditions \[
 R(1-F_R)/(1-x)\le F_R'\le F_R/(Rx)
\] follow with equality on the respective branches, since \(F_R(1-x+R^2x)\ge R^2x\). To check the latter on the left use \(x=a z^R,F_R=bz\); on the right \(1-x=bz,1-F_R=az^R\). Both reduce to \(1+(R-1)z^R\ge Rz^{R-1}\), 0\ensuremath{\leq}z\ensuremath{\leq}1, which follows by differentiating the difference (nonincreasing to zero at1). At R=1 the diagonal suffices.

At \(y=F_R(x)\), under any paired scalar flows whose up rates B and down rates A have reciprocal ratios at most R, the normal velocity is bounded by \[
 \dot y-F_R'(x)\dot x
 \le B_-[R(1-F_R)-(1-x)F_R']
 +A_-[xF_R'-F_R/R]\le0 .
\] Thus their finite-time flows preserve the subgraph (use ODE comparison in the interior and continuity at endpoints; the scalar fields are affine Lipschitz). A common affine map \(sx+b_0\), \(s,b_0\ge0,s+b_0\le1\), preserves the same region by concavity: it is a convex combination of x,1,0. No factor R is multiplied per block. This argument equally applies with the two worlds exchanged.

Starting from the common terminal value of §5.3, iterate the clipped paired flow arrays and common high kernels backward. With \(R=\exp(2dL_K)\) the difference is bounded by tanh(d L\_K). Add all errors: \[
 |p(d)-p(-d)|\le \tanh(d L_K)+o_{T,\xi}(dK^2)
                 +C_T(dK^2)\xi^{1/(2R_T)}. \tag{6.2}
\] Fix xi in (0,1/4) while taking n\ensuremath{\to}infinity; constants are uniform in all words and \(0<dK^2\le T\). Since tanh is 1-Lipschitz, replace dL\_K by \(c_*dK^2\) at cost \(o_T(dK^2)\). Divide the positive excess by dK\ensuremath{^{2}}, take limsup over n and the whole bias interval and all words, then let xi\ensuremath{\to}0. This proves the sharp uniform upper with the required local relative remainder. No rate-matching assumption was imposed where survival is tiny. The exact finite-bias ordered reduction in Appendix A gives the same upper for general four-state deterministic controllers and, by presampling independent randomness and linearity, stochastic controllers.

\subsection{Legal matching lower for all sufficiently large horizons}\label{legal-matching-lower-for-all-sufficiently-large-horizons}

Consider the following alternating challenge. Let \(k=\lfloor K/2-10\log_2 K\rfloor\), \(f=2^{-k}\), \(g=\lfloor k\ln2/f\rfloor\). A G\_k group is k\ensuremath{-}1 copies of (123;133) followed by (112;122). From input2, every group retains2 iff a plus appeared; otherwise it fails into1, fixed thereafter in that test. Repeat g groups, append (244;244) to send success to anchor4, failure to live2. The reflected lower challenge (reflect labels and swap signs) sends success to anchor0, failure to2. All maps nondecreasing, every slot paid. Put \[
 a(t)=(1-q_-(t)^k)^g,\quad b(t)=a(-t),\quad p_0=a(0),\quad M=\lceil k/p_0\rceil .
\] Alternate M upper/lower pairs from live2, and reject terminal live states. The paid length \(2M(kg+1)=O(k^3 2^{2k})\ll n\); pad with legal identities to exactly n.~The threshold word compiles to four physical states by Appendix A. The exact two-world gap is \[
 P(d)-P(-d)=\frac{a(d)-b(d)}{a(d)+b(d)-a(d)b(d)}
       [1-((1-a(d))(1-b(d)))^M].
\] Uniformly on I, \(q_-(t)^k=f(1+O_T(1/K))\), so \[
 \partial_t\ln a(t)=gkq_-(t)^k/[(1-t)(1-q_-(t)^k)]
       =(c_*+o_T(1))K^2 .
\] Then \(\ln(a(d)/b(d))=2(c_*+o_T(1))dK^2\) and the first factor equals tanh(one-half this log ratio) times \(1+O_T(p_0)\). The tanh is O\_T(dK\ensuremath{^{2}}); the bracket is \(1-O_T(e^{-C_T k})\) for positive C\_T because both hazards are uniformly comparable to \(p_0\sim2^{-k}\). Both errors have the correct local factor. This is a matching lower for every sufficiently large n, not a subsequence.

For the local coefficient, the exact acceptance on the matching word is \[
 P(t)=a(t)\sum_{j=0}^{M-1}[(1-a(t))(1-a(-t))]^j.
\] The pair-continuation derivative vanishes at fairness. Hence \[
 P(0)=\frac{1-(1-p_0)^{2M}}{2-p_0}\to\tfrac12,
 \qquad P'(0)=\frac{gkf}{1-f}P(0)\sim\frac{\ln2}{8}K^2 .
\] The true first-absorption Fisher on this family is exactly \[
 \left(\frac{gkf}{1-f}\right)^2\frac{1-(1-p_0)^{2M}}{1-p_0}.
\] Together with (4.4) and \(|p'|^2\le p(1-p)J_{\rm real}\le J_{\rm real}/4\), after the derivative-linear ordering of Appendix A, this proves Theorem 2. The finite-bias comparison and the uniform lower prove Theorem 1.

\section{Discussion}\label{discussion}

The four-state advantage is fully fixed at the critical logarithmic scale: below it the bit advantage is asymptotically linear, and on the scale it follows a hyperbolic tangent. The result applies to genuinely nonreset time-dependent feedback; the attaining construction can nevertheless be chosen as a sequence of simple alternating tests. The real-death charging and ratio-clipping arguments avoid both an untrue balance condition across worlds and an unphysical reduction of memory. The proof does not establish a width-five formula, a variable-width sharp curve, an adaptive stopping theorem, a quantum-controller analogue, or a hardware performance claim. The finite diagnostics in the reproducibility package check exact slot compilation and analytical inequalities; the asymptotic conclusions rely on the proofs.

\appendix
\section{Exact order reduction and inverse compilation}\label{appendix-a.-exact-order-reduction-and-inverse-compilation}

\subsection{Deterministic maximizers}\label{a.1-deterministic-maximizers}

For a stochastic controller with independently sampled input-exogenous randomness, sample at time zero all the random choices for every slot, current state, sign, and terminal decision. For each fixed outcome of this randomness, the controller is a deterministic finite clock. Averaging recovers its acceptance at every bias \(t\) and its derivative (there are finitely many deterministic tables for fixed w and ell). Thus a linear objective in the terminal probabilities, or in \(p(t),p'(t)\) at a fixed t, has a deterministic maximizer. Complementation handles an absolute difference. This reduction does not give the device new carried state; it is a convexity argument over deterministic choices. If arbitrary external shared private randomness is permitted, condition on its entire exogenous realization first.

We will need two types of linear objective:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(p(d)-p(-d)\) for \(0<d<1\).
\item
  \(p'(t_0)-\lambda p(t_0)\) for any fixed \(-1<t_0<1\) and real \(\lambda\).
\end{enumerate}

For \(-p'(t_0)-\lambda p(t_0)\), complementing sign inputs and using coordinate \(-t_0\) instead of \(t_0\) reduces it exactly to case 2. A proof of the positive derivative bound can therefore be used for its negative as well; no symmetry of an individual test is assumed.

\subsection{Ordered envelope lemma}\label{a.2-ordered-envelope-lemma}

Let a finite set of destination lines \(L_j(r)=m_j r+b_j\) be given. Order by nondecreasing slope, use the largest intercept among parallel lines and one representative for identical lines. A pointwise maximizer can be chosen nondecreasing in this destination order as r increases. Indeed if \(r<r'\) and i maximizes at r, j at r', adding \(L_i(r)\ge L_j(r)\) and \(L_j(r')\ge L_i(r')\) yields \[
(m_j-m_i)(r'-r)\ge0.
\] Tie-breaking by the largest slope (and a fixed order on identical lines) also works at repeated r. Thus the winning atom sets lie in consecutive portions of the total order. The mass-weighted average of the r's in any nonempty portion is between its extremal r's; consequently these averages are in destination order. Empty destination positions may be inserted at arbitrary positions compatible with the chosen line order, and ignored in the averaging assertion.

\subsection{Exact finite-bias ordering}\label{a.3-exact-finite-bias-ordering}

Start from a deterministic maximizing controller for case 1. At a physical boundary sort all reachable states by likelihood ratio \(r_i=v_i/u_i\), where \(u_i=P_{-d}(i)\), \(v_i=P_d(i)\). Every reachable state has positive mass in both worlds because every finite sign word has positive probability in both. Upon appending sign x its incoming atom mass pair is \((U,V)=(u_iP_{-d}(x),v_iP_d(x))\). Its ratio is \[
V/U=r_i P_d(x)/P_{-d}(x),
\] nondecreasing in i and in x (order \(-1<+1\)). Hold the subsequent suffix fixed. If destination j has suffix acceptance probabilities \(a_j^-,a_j^+\), choosing j for that atom contributes \(U[(V/U)a_j^+-a_j^-]\) to the objective. Each atom is a separate state-sign combination, so optimizing its destination independently is a valid deterministic slot update. Lemma A.2 with slopes \(a_j^+\) gives a nondecreasing choice of destination in both state and sign. Merging preserves the order because each merged ratio is the u-mass-weighted average of the incoming ratios. Relabel suffix states accordingly.

More formally, perform the greedy rerouting with \textbf{reachable labels only}, allowing at most w, followed by filling unreachable labels at each boundary. Order the reachable destination list by winning slope; relabel it and its suffix maps. At the very end each layer's reachable ordered states are embedded as the upper positions of a common w-element chain; set transitions out of dummy lower positions to the smallest target position, which may be a dummy if present. For reachable positions the chosen destinations preserve order and are all reachable by definition. This padding does not change reachable transitions or values. It avoids any possibility of destroying earlier monotonicity by moving a previously unused label.

At each step the modified global word attains at least its former objective, hence remains a maximizer. Previously fixed reachable incoming maps are unchanged except for order-preserving relabeling. Induct on the slot number. At the final boundary the optimal terminal payoff accepts exactly the states \(v_i-u_i>0\) (ties resolved consistently), an upper tail in likelihood ratio. Null states can be completed with an upper-tail terminal payoff without affecting the objective. Thus an exact finite-bias maximizer exists whose physical slot maps are nondecreasing in the current ordered state and in the sign, and whose final accepting set is an upper tail.

\subsection{Exact derivative-linear-objective ordering}\label{a.4-exact-derivative-linear-objective-ordering}

For case 2, evaluate at fixed \(t_0\). At a boundary let u\_i be the reachable mass and \(u_i'\) its derivative, and sort by score \(s_i=u_i'/u_i\). Upon adding sign x the atom mass U is positive, and its updated derivative V satisfies \[
V/U=s_i+\frac{x}{1+t_0x}.
\] The added score is increasing in the sign x. Hold the suffix fixed; destination j contributes \(V f_j+U(f'_j-\lambda f_j)\), where \(f_j,f'_j\) are the suffix acceptance and derivative starting at j. Hence optimize the affine line in \(V/U\) with slope \(f_j\). Lemma A.2 implies monotone assignment, and the merged score is the mass-weighted average of its atom scores. Repeat the same layerwise maximizer-preserving rerouting and dummy padding as in A.3. On the final layer select state j when \(u'_j-\lambda u_j>0\), an upper tail of its score; zero-mass states and ties are harmless.

This is the exact ordering of the \textbf{linear} objective at a fixed t\_0, not differentiation of a t-dependent maximizing word. In particular it can be used with a tangent slope \(\lambda\) of a concave upper envelope.

\subsection{Inverse upper-tail compilation (all slots paid)}\label{a.5-inverse-upper-tail-compilation-all-slots-paid}

Let physical labels be \(1,\ldots,w\) in ascending order. The increasing tail-mass vector is \((p_0,\ldots,p_w)\) with \(p_k=P(i\in T_k)\), \(T_k=\{w-k+1,\ldots,w\}\), \(T_0=\varnothing\), \(T_w=\{1,\ldots,w\}\). For a nondecreasing physical map \(f_x\), \(f_x^{-1}(T_k)\) is an upper tail \(T_{m_k^x}\). These indices are nondecreasing in k, with anchors \(m_0^x=0,m_w^x=w\). Since \(f_-\le f_+\), \(m_k^-\le m_k^+\). Therefore the update is exactly \[
p_k^{\rm new}=q_-(t)p_{a_k}+q_+(t)p_{b_k},\quad a_k=m_k^-,\ b_k=m_k^+.
\] Conversely take any two nondecreasing index arrays \(a\le b\) on k=0,\ldots,w with the anchors fixed. For x=-,+ set \(m^-=a,m^+=b\), and \[
 f_x(i)=w+1-\min\{k\in\{1,\ldots,w\}:i\in T_{m_k^x}\}.
\] The minimum always exists at k=w. This map is nondecreasing in i; \(b\ge a\) lowers the minimum for +, hence \(f_-\le f_+\). Its inverse-image tails are exactly the prescribed arrays. The physical map and threshold update are inverse descriptions of the same paid slot, including sign-independent relabeling/identity slots. Choose the last physical upper tail, and expand its expectation through the affine maps in reverse clock order using independent signs with the same bias. The result is the threshold walk on \(1,\ldots,w-1\) with absorbing 0,w, terminal payoff \(1_{\{\text{initial physical state}\in T_k\}}\). This threshold walk is analytical, not an added observation or physical state.

\textbf{Conclusion of Appendix A.} Both optimizing reductions and the exact inverse compile are established for any fixed w, in particular w=3 and w=4. Width-three derivative reduction is used in Appendix B; width-four finite-bias and fair-derivative reductions are used in the main proofs. No stochastic path steering, free relabeling time, or extra physical state has been introduced.

\section{Uniform width-three rare-event sensitivity}\label{appendix-b.-uniform-width-three-rare-event-sensitivity}

\textbf{Theorem B.1.}

For fixed \(T<\infty\), every paid three-state test of length \(0\le\ell\le n\), and \(|t|\le d\le T/K^2\), there are uniform nonnegative bounds \(r_{K,T}=o_T(K)\), \(B_{K,T}=O_T(K)\) such that \[
\boxed{|p'(t)|\le[\log_2(\ell+1)+r_{K,T}]p(t)\ln(1/p(t))+B_{K,T}p(t)+4ne^{-40K}.}\tag{B.1}
\] The same inequality holds with \(1-p\) replacing p.~Continuously extend \(p\ln(1/p)=0\) at p=0. The functions \(r_{K,T},B_{K,T}\) depend on n,T, not the clock, \(\ell\), or evaluation bias. This is the exact input needed by the width-four clamping lemma. We prove it without using any width-four constant or crossover result.

\subsection{Ordered two-live-label walk and wedge}\label{b.1-ordered-two-live-label-walk-and-wedge}

First consider an ordered width-three test via Appendix A. Its threshold walk has live labels 1,2 and absorbing 0,3. The live matrix at slot i is \(M_i=q_-D_i^-+q_+D_i^+\), where \(D_i^\pm\) have each row either zero or a unit row. If an ordered deterministic live matrix has rank two, it must be identity. Delete slots with \textbf{both} matrices identity only from analytical indexing; such slots have no effect on survival or score. The paid length \(\ell\) is still the resource upper bound. For all remaining slots, \[
 |\det M_i|\le Q:=(1+d)/2.
\] Indeed one identity branch gives \(M=xI+(1-x)D\), with \(\det D=0,0\le\operatorname{tr}D\le1\). Its determinant is \(x^2+x(1-x)\operatorname{tr}D\le x\le Q\). If neither branch is identity the two individual determinants vanish; the mixed coefficient in dimension two has absolute value at most 2 so \(|\det M|\le2q_-q_+\le1/2\le Q\). Everything below also applies to a fixed paid prefix.

For N retained slots, from the chosen live start define \[
w_i=w_{i-1}M_i,\ S_i=w_i\mathbf1,\ u_i=w_i/S_i,\quad H_i=-\ln S_i,\quad
b_i=S_i/S_{i-1},\ h_i=1-b_i,\ \alpha_i=-\ln b_i.
\] Only normalize when \(S_i>0\). Positive probability of every sign string at interior bias implies structural vanishing survival or atoms if zero. Set H\_0=0; until extinction \(H_i=\sum_{r\le i}\alpha_r\).

At a fixed bias, for any subset G of input slots let \(\partial_G\) denote varying the bias only at G and holding all other slots' biases at that fixed value. Define the wedge \(W_i=w_i\wedge\partial_G w_i\). Exactly \[
 W_i=(\det M_i) W_{i-1}+(w_{i-1}M_i)\wedge(w_{i-1}\partial_G M_i),
 \qquad (\partial_G u_i)_2=W_i/S_i^2. \tag{B.2}
\] The forcing is uniformly bounded since live masses are \ensuremath{\leq}1 and entries of \(\partial_G M_i\) are bounded; zero on unscored slots. With \(W_0=0,Q\le3/4\) eventually, \(|W_i|\le C\) uniformly for ANY G.

For old sources before index j, set all subsequent derivative sources to zero. The wedge is multiplied by the intervening determinants. This gives both \[
 |(\partial_G u_i)_{2,\rm old}|\le C Q^{i-j}/S_i^2,
 \quad
 |(\partial_G u_i)_{2,\rm old}|\le Q^{i-j}(S_i/S_j)^{-2}|(\partial_Gu_j)_2|.\tag{B.3}
\] A common derivative of the incoming total mass cancels under normalization. These inequalities do not require either coordinate of u\_i to be positive individually.

\subsection{Coarse conditional score estimates}\label{b.2-coarse-conditional-score-estimates}

The recent source derivative of a live coordinate with the entrance normalized row frozen is the conditional covariance of its endpoint indicator with the paid sign score over that recent window. At most m signs contribute, each score \(x/(1+tx)\) of magnitude at most \(1/(1-d)\) and mean zero. Its absolute magnitude is at most \(2m/(1-d)\). Choose \(m=\lceil(2H_i+1)/|\ln Q|\rceil\), truncated at the beginning (then old part zero); B.3 yields \[
 |(\partial_G u_i)_2|\le C_T(1+H_i). \tag{B.4}
\] For an anchor event at the next slot, let h be its conditional probability given survival S=S\_\{i-1\}; if h=0 it vanishes identically, and the following inequality is unnecessary. With m recent active history slots, old part magnitude \ensuremath{\leq}\(CQ^m/S^2\), since a hazard is a linear functional of u with coefficients in {[}0,1{]}. Recent part is the derivative of A/B where A is survival through that window plus specified anchor hit, B is window survival. Each log derivative is bounded by number of scored signs divided by \(1-d\), so it is at most \(2(m+1)h/(1-d)\). Take \(m=\lceil[\ln(1/(S^2h))+1]/|\ln Q|\rceil\), or truncate to zero old history. Thus \[
 |h'|\le C_T h[1+\ln(1/(S^2 h))]. \tag{B.5}
\] A terminal sign-independent payoff map on the two live states can simply be treated as a final anchor lottery with no additional score; the same bound holds with the m+1 estimate. All such terminal maps are not new paid observations. For h\textgreater0 and S\textgreater0 this bound remains valid even on extremely rare events; no additive floor divided by h occurs.

\subsection{Sharp logarithmic survival derivative for paid prefixes}\label{b.3-sharp-logarithmic-survival-derivative-for-paid-prefixes}

We prove for any paid survival prefix of length at most \(\ell\), with \(H=H_N\le C_0 K\) for any fixed \(C_0\) (we later take \(C_0=40\)), \[
 |H'|\le [\log_2(\ell+1)+o_{T,C_0}(K)]H+O_{T,C_0}(K^{-11}). \tag{B.6}
\] If terminal survival is zero, the event is structural and never enters this finite-H assertion. If H=0 survival is identically one at every bias, so the derivative vanishes. For H finite all S\_i\textgreater0 and all b\_i\textgreater0. No normalization at complete extinction is needed.

For log b\_i split the derivative sources at entrance j\textless i, and freeze the actual normalized row at j for the recent part. By B.3 and B.4, the old contribution to \(\partial_G\ln b_i\) satisfies \[
|\partial_G\ln b_i|_{\rm old}
 \le C_T(1+H_j) Q^{i-1-j}(S_i/S_j)^{-2}. \tag{B.7}
\] Indeed propagate the old normalized derivative to i-1; the derivative of b\_i is a row functional with bounded difference of row survival coefficients, divided by b\_i for the log. The factor \((S_{i-1}/S_j)^{-2}/b_i\le(S_i/S_j)^{-2}\), since \(b_i\le1\). If j=0 omit the old contribution.

For the recent window let B be survival through i-1, A survival through i, \(D=B\setminus A\), and Z the sum of scored signs' likelihood scores in the window. Starting from the frozen entrance mixture, A and B have probabilities \(S_i/S_j,S_{i-1}/S_j\). The exact log derivative of b\_i is \[
\partial_{\rm rec}\ln b_i=E[Z\mid A]-E[Z\mid B]
  =\frac{h_i}{b_i}(E[Z\mid B]-E[Z\mid D]).\tag{B.8}
\] If h\_i=0, the derivative is zero and no conditional D is needed. The scored signs in a window of at most m slots are independent and centered, even if the initial row is drawn from its frozen mixture. For any event J of positive probability, conditional Jensen and the score moment bound give \[
 |E[Z\mid J]|\le C_T\sqrt{m\ln(1/P(J))},\qquad
 |Z|\le m/(1-d).
\] For completeness, a single score is supported in {[}-2,2{]} for large n.~The second derivative of its log moment-generating function is a tilted variance at most 4, and value/first derivative vanish at zero. Thus \(\ln Ee^{sZ}\le2ms^2\) by independence; use \(s E[Z\mid J]\le\ln Ee^{sZ}+\ln1/P(J)\), both signs of s, and optimize. This proves the stated conditional estimate also for mixed entrance states.

\textbf{Trimming heavy loss windows.} Write \(R_0=K^{1/4},\eta_0=K^{-1/8}\) (these are Appendix B auxiliary quantities, not the width-four thresholds). Fix \[
 m=\left\lceil\frac{\ln(\ell+1)+2R_0+12\ln K+2}{|\ln Q|}\right\rceil,\qquad
 M=\left\lceil\frac{\ln(\ell+1)+2C_0K+12\ln K+2}{|\ln Q|}\right\rceil .
\] Then \(m=\log_2(\ell+1)+o_T(K)\), \(M=O_{T,C_0}(K)\); this holds uniformly for \(\ell\le n\) because \(Q=1/2+O_T(K^{-2})\). Treat retained active indices as a line of N positions. Each length-at-most-M window ending at i (including i, truncated at the beginning) is declared heavy if its sum of \(\alpha_r\)'s exceeds \(R_0\). Mark the union of all such windows. A maximal disjoint collection has at most \(H/R_0\) members; each other heavy window intersects a selected member, and every interval of length \ensuremath{\leq}M meeting a selected interval of length \ensuremath{\leq}M lies in its M-expanded interval. Hence the number of marked positions is at most \(3MH/R_0\). No random path event or adaptive physical clock is selected: these sets are chosen from the deterministic base survival profile at the differentiation point and then held fixed.

Write the derivative of H as marked plus unmarked sources. The marked part is exactly minus the conditional expectation of the marked sign-score sum given terminal survival, so is at most \[
\frac{3MH}{R_0(1-d)}=o_{T,C_0}(K)H.
\] It is charged ONCE, not at each heavy window. Let G be the unmarked slots. At a heavy i use the last M slots as its recent window; it has no G sources and the old bound B.7 is \(O_{T,C_0}(K^{-11}/(\ell+1))\), since \(H_i-H_j\le C_0K\) and \(H_j\le C_0K\). At a nonheavy i use the last m slots; their \(\alpha\)-loss is at most \(R_0\), giving the same old bound by the definition of m. Truncated windows starting at zero have no old source. At most \(\ell\) old contributions therefore sum to \(O(K^{-11})\).

At nonheavy i, A and B in B.8 have probability at least \(e^{-R_0}\) (this includes the loss at i because the window definition includes i). If \(h_i\le\eta_0\), use the pointwise m/(1-d) bound on the D mean, the conditional estimate \(C_T\sqrt{mR_0}\) on the B mean, and \(h_i/b_i\le(1+O(\eta_0))\alpha_i\). Then \[
|\partial_{\rm rec}\ln b_i|
\le \alpha_i(1+O(\eta_0))[m/(1-d)+C_T\sqrt{mR_0}]
\le\alpha_i[\log_2(\ell+1)+o_T(K)].
\] For \(h_i>\eta_0\), the A-minus-B expression instead bounds the recent derivative by \(C_T\sqrt{mR_0}\). There are at most \(H/\eta_0\) such indices; the total is \(O_T(H K^{3/4})=o_T(K)H\). Summing all terms including the marked sources and old remainders proves B.6. This is the sharp prefix estimate from [5, Section 8.2] with the fixed cutoff constant \(C_0=40\), expanded here; its loss-window accounting is independent of any width-four lemma.

\subsection{Turning prefix survival into an arbitrary rare terminal probability}\label{b.4-turning-prefix-survival-into-an-arbitrary-rare-terminal-probability}

After the last sign slot in the ordered walk, implement its terminal Boolean payoff (at the prescribed physical initial state) as a deterministic anchor map on any surviving live label. This is just the terminal evaluation, not an extra paid action. Stop normalizing after structural extinction; later terms have mass zero. Let \(a_i=S_{i-1}h_i^{(1)}\) be actual acceptance absorption mass at slot i (including the terminal map). Then \[
p=\sum_i a_i .
\] These are disjoint first-acceptance exits. Write \(H_{i-1}=-\ln S_{i-1}\) for their entrance losses. For any v\ensuremath{\geq}0, \[
\sum_{i:H_{i-1}>v}a_i\le \min(p,e^{-v}).
\] After first crossing below \(e^{-v}\) survival, all later acceptance must come from that surviving mass or less. Integrating in v yields \[
\sum_i a_iH_{i-1}\le p(\ln(1/p)+1). \tag{B.9}
\] Also, entropy concavity on the at most \(\ell+1\) actual acceptance exits yields \[
\sum_i a_i\ln(1/a_i)\le p\ln((\ell+1)/p). \tag{B.10}
\] Zero mass terms are interpreted continuously.

Differentiate \(p=\sum_i S_{i-1}h_i^{(1)}\) for the fixed ordered clock. For prefix loss \(H_{i-1}\le40K\), apply B.6 with the paid length upper bound \(\ell\) to the log survival derivative; sum these terms using B.9: \[
\sum_{i:H_{i-1}\le40K} a_i |S_{i-1}'/S_{i-1}|
 \le [\log_2(\ell+1)+o_T(K)]p(\ln(1/p)+1)+O_T(K^{-11})p .
\] For \(H_{i-1}>40K\), the raw score of at most \(\ell\) signs gives \(|S'_{i-1}/S_{i-1}|\le 2\ell\), and B.9's tail assertion at \(v=40K\) bounds that part by \(2\ell e^{-40K}\le2ne^{-40K}\). This is where the explicit additive floor comes from. No log relative bound is applied to a prefix below that floor.

Use B.5 for all positive \(h^{(1)}_i\), including the terminal map with no new coin: \[
S_{i-1}|(h_i^{(1)})'|\le C_T a_i[1+H_{i-1}+\ln(1/a_i)] .
\] Summing using B.9--B.10 gives \(O_T(p\ln(1/p)+Kp)\) (also valid for \(\ell=0\), for which p is bias-independent). The O\_T(1) multiplying the entropy can enter the uniform \(o_T(K)\) remainder in the coefficient; remaining O\_T(K)p terms enter \(B_{K,T}p\). Thus the upper is precisely B.1 for every ordered test, with the stated generous \(4ne^{-40K}\) floor. Notice that the \(O_T(K^{-11})\) prefix error was multiplied by actual exit mass, contributing \(O_T(K^{-11})p\); it did not create a larger absolute floor.

\subsection{Concave tangent ordering transfers the bound to arbitrary tests}\label{b.5-concave-tangent-ordering-transfers-the-bound-to-arbitrary-tests}

Choose nonnegative common constants so \[
F(z)=[\log_2(\ell+1)+r_{K,T}]z\ln(1/z)+B_{K,T}z+4ne^{-40K}
\] is the preceding uniform bound. It is concave on {[}0,1{]}, including endpoints. Fix a deterministic test with probability z=p(t) in (0,1); choose \(\lambda=F'(z)\). By Appendix A, the maximum of \(p'(t)-\lambda p(t)\) over all deterministic tests is attained by an ordered one. For its probability w, the proven ordered derivative bound gives \[
p'(t)-\lambda p(t)\le \max_{0\le w\le1}\{F(w)-\lambda w\}=F(z)-\lambda z .
\] Hence \(p'(t)\le F(z)\) for the original arbitrary test. Reflect signs and evaluation bias for the negative derivative, using the same uniform constants. At z=0 or1 all sign strings have positive mass, so a deterministic test is a structural constant and the derivative is zero. For stochastic tests, pre-sample the exogenous randomness: applying the bound to each deterministic component, triangle inequality followed by concavity of F yields the same inequality for the mixture. Complementing the terminal bit applies exactly the same result to \(1-p\).

\textbf{Conclusion of Appendix B.} B.1 is fully established uniformly on the required interval, for arbitrary three-state terminal events and complements, with exactly the needed floor. In particular the width-three input is no longer an unproved mathematical premise of the width-four proof. The proof invokes Appendix A, elementary two-by-two determinant/score identities, elementary conditional exponential moments, and the disjoint-exit entropy bound, not any result from the width-four argument.

\section*{AI disclosure}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.

\section*{References}\label{references}

{[}1{]} J. Brody and E. Verbin, \emph{The Coin Problem and Pseudorandomness for Branching Programs}, FOCS (2010). Authors' corrected version: \url{https://www.cs.swarthmore.edu/~brody/papers/TheCoinProblemFOCS.pdf}. The retracted original lower-bound argument is not used.

{[}2{]} J. Steinberger, \emph{The Distinguishability of Product Distributions by Read-Once Branching Programs}, CCC (2013). \url{https://doi.org/10.1109/CCC.2013.33}.

{[}3{]} G. Cohen, A. Ganor and R. Raz, \emph{Two Sides of the Coin Problem}, APPROX/RANDOM (2014), 618--629. \url{https://doi.org/10.4230/LIPIcs.APPROX-RANDOM.2014.618}.

{[}4{]} M. Braverman, S. Garg and O. Zamir, \emph{Tight Space Complexity of the Coin Problem}, ECCC TR21-083 (2021). \url{https://www.ias.edu/sites/default/files/BrGaZa21.pdf}.

{[}5{]} L. Tao, \emph{Sharp local coin discrimination with three states and four-state survival engines}, Hexagon hexagon:2612.09146v1 (27 December 2026), integrated Revision 5, Sections 8.2 and 9. \url{https://hexagonmath.org/2612.09146v1}.

\end{document}